\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\End}{\operatorname{End}}

\newcommand{\cl}{\operatorname{cl}}
\newcommand{\CH}{\operatorname{CH}}

\newcommand{\pproof}[1]{\par\noindent\hyperref[#1]{\textit{Proof in Section~\ref*{#1}.}}}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}

\newtheorem{theorem}[lemma]{Theorem}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\Sp}{\operatorname{Sp}}

\newcommand{\Proofgraph}{\tikzset{box/.style={draw,rounded corners=2pt,inner sep=4pt,align=center,font=\small,text width=39mm}, ext/.style={box,dashed,draw=citeblue},result/.style={box,thick,fill=gray!9},go/.style={-Stealth,thin}}}
\title[Integral invariants of frame stabilizers]{Sharp integral generation for orthogonal frame stabilizers and cycle tests on mixed products}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\date{2 January 2027}

\makeatletter
\def\@setauthors{\begingroup\normalfont\centering
  \begin{tabular}{@{}c@{\hspace{2.7em}}c@{}}
  \textsc{Santiago Pineda Montoya}&\textsc{Vedran Men{\dj}u\v{s}i\'c}\\[2pt]
  \small Colombia&\small Croatia
  \end{tabular}\par\nobreak\vspace{5pt}
  {\small\scshape Research manuscript\par}\endgroup}
\makeatother
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Sharp integral generation for orthogonal frame stabilizers and cycle tests on mixed products}}
\begin{document}
\begin{abstract}
Fix a primitive sublattice in a unimodular symmetric lattice at an
odd prime. Let $m$ be the moving rank and $a$ the radical dimension
of the fixed form after reduction. For $a<m$ the exact input size
for the special orthogonal invariants is $m+a$, even with contractions.
For a projective K3 surface with full special orthogonal Hodge group, moving rank at least three and $a<m$, one
volume tests integral algebraicity in every degree. Its cycle ideal
is the uniform annihilator ideal over all powers. For the full
orthogonal group pairings and fixed vectors suffice even when $a=m$.
For $a=m$ and $\ell>m$ we obtain a contraction theorem for the special orthogonal group using a divided exterior tensor. For odd $\ell\le m$ we show exactly why the unipotent lifting step fails. We also treat alternating forms in every residue characteristic and mixed products with correlated determinant characters.
\end{abstract}
\maketitle\tableofcontents
\section{Introduction}
The determinant in the rational Hodge theory of powers of K3 surfaces
is described by Varesco \cite[Theorem 2.16]{var} using the group
calculated by Zarhin \cite{zar}. Integral generation asks a further
question. A splitting into algebraic and moving directions can
have a denominator at the very prime where one wants a cycle.
Pineda Montoya and Men\dj u\v{s}i\'c \cite[Theorem~2.1 and Lemma~2.2]{pm} compute, under residual rank conditions, the image
of diagrams of input size at most the moving rank in a top exterior quotient. This image and the full lattice of invariant tensors are different targets. Even in length $N$, passage from an alternating tensor to its exterior class can introduce the factor $N!$.
The rank-seven orientation calculation of \cite{ori} and the
Smith form problem of \cite{smith} concern, respectively, a
particular geometric family and the elementary divisors of a
contraction pairing. We ask for the entire tensor lattice, allowing the input size
itself to vary. Ercan \cite{erc} obtains a bound exponential in the power assuming rational algebraicity on all powers. In our orthogonal setting the same local ideal works on every power, but that ideal could be zero. We do not infer its nonvanishing from the invariant calculation. No rational cycle conjecture is needed for the
reductions below.

Let $R$ be a complete discrete valuation ring of mixed
characteristic $(0,\ell)$ with uniformizer $\pi$, fraction field
$K$ and perfect residue field $k$. Let $(V,B)$ be free unimodular
of rank $N$, symmetric for $\ell$ odd or alternating at any $\ell$.
Let $L\subset V$ be a primitive submodule of rank $d$ with
nonsingular generic form. Set
\[
       T=L^\perp,\quad m=N-d,\quad
       a=\dim_k\operatorname{rad}(L_k),\quad M=m+a .
\]
Subscripts denote scalar extension. Unimodularity and primitivity
identify $T_k$ with $L_k^\perp$, so $0\le a\le m$. Take $m\ge2$,
and $m\ge3$ for the special orthogonal assertions unless stated
otherwise. The generic group $J$ acts trivially on $L_K$ and is
$\SO(T_K)$, $\mathrm O(T_K)$ or $\Sp(T_K)$ as appropriate.
Always take algebraic group invariants, so
\[
                I_n(J)= V^{\otimes n}\cap (V_K^{\otimes n})^J .
\]
Take $I_0(J)=R$, and $n$ a nonnegative integer throughout. An input bound $b$ means that all $I_n$ are spanned by permutations
of tensor products of elements of $I_j$ with $j\le b$. For the contraction version allow also any number of evaluations by $B$
on pairs of slots, including internal slots. The metric tensor
is the inverse of $B$ in $V\otimes V$. A volume is the signed
tensor of a basis, with no division by a factorial.

\begin{introtheorem}[Sharp size]\label{A}
For $J=\SO(T_K)$ and $a<m$, the two least input bounds coincide.
\[
                   b_{\rm product}=b_{\rm contraction}=m+a.
\]
Split off a unimodular summand $L_0$ of $L$ of rank $d-a$ and
put $V'=L_0^\perp$. Fixed vectors, the metric and one volume of
$V'$ generate with contractions. Without contractions include its
partial contractions by fixed vectors. For $J=\mathrm O(T_K)$ or
$\Sp(T_K)$ fixed vectors and the metric generate by products for
every $a$, including $a=m$.
\end{introtheorem}
\pproof{proofA}

For a product of symmetric systems indexed by $1\le i\le t$ take
$a_i<m_i$, $m_i\ge3$. Allow a joint generic group which contains
$\prod_i\SO(T_{i,K})$ and whose determinant image is
$H\subset\{\pm1\}^t$. It is understood to act through the
orthogonal product. Define the binary linear code
\[
 C=\{c\in\F_2^t:\prod_i h_i^{c_i}=1\ \text{for all }h\in H\},
 \quad \operatorname{wt}(c)=\sum_{i:c_i=1}M_i,\qquad
 \Omega_c=\bigotimes_{i:c_i=1}\Omega_i ,
\]
with $\Omega_i$ a volume of $V'_i$. Write $\mathcal M(C)$ for
the nonzero codewords with inclusion-minimal support.

\begin{introtheorem}[Mixed products]\label{B}
With slots labelled by their systems, the sharp disjoint product
bound is
\[
        b_{\rm product}=\max(\{2\}\cup\{\operatorname{wt}(c):c\in\mathcal M(C)\}).
\]
Under contractions in matching systems the following criterion
holds. For a word $w=(i_1,\ldots,i_n)$ write $I_w$ for the integral intersection with the generic joint invariants in $\bigotimes_j V_{i_j}$, as for a single system. The word $w_c$ lists the slots of $\Omega_c$ in system order. Put $\Omega_0=1$ in the empty word. Let $A_w\subseteq I_w$ be submodules
for all words $w$, closed under all indicated operations and
containing the fixed vectors, units and metrics. Then
\[
 \bigcap_w\operatorname{Ann}_R(I_w/A_w)=
       \bigcap_{c\in C}\{\lambda\in R:\lambda\Omega_c\in A_{w_c}\}.
\]
For equality of $A_w$ and
$I_w$ everywhere it suffices and is necessary to test
$\Omega_c$ for $c\in\mathcal M(C)$.
\end{introtheorem}
\pproof{proofB}

\begin{introcorollary}[A single cycle ideal]\label{C}
Let $S$ be a complex projective K3 surface with
$\End_{\rm Hdg}(T_\Q)=\Q$, where $T$ is its transcendental lattice.
Take $V=H^2(S,\Z_\ell)(1)$ in Betti cohomology and
$L=\operatorname{NS}(S)\otimes\Z_\ell$ for $\ell$ odd.
Suppose $a<m$ and $m\ge3$. Write $Q_{n,i}$ for integral Hodge
classes modulo classes of cycles on $S^n$ in codimension $i$,
tensored with $\Z_\ell$. Let $D_\ell$ be the unique generator of their common annihilator ideal chosen from $\{0\}\cup\{\ell^j:j\ge0\}$. Let $\cl$ denote the cycle class map. Then
\[
  \bigcap_{n,i}\operatorname{Ann}_{\Z_\ell}Q_{n,i}=
 \{\lambda:\lambda\Omega\in\cl(\CH^{M}(S^{M})\otimes\Z_\ell)\},
 \quad M=m+a,\quad \Omega=\operatorname{vol}(V').
\]
In particular $D_\ell=1$ if and only if
this one class is realized. For a K3 surface over a field $k_0$ of characteristic different from the odd prime $\ell$, take $V=H^2_{\mathrm{\acute et}}(S_{\overline{k_0}},\Z_\ell)(1)$ and $L$ the completed geometric divisor lattice. Assume $m\ge2$, the full orthogonal group as Zariski closure on $T_{\Q_\ell}$, divisor generators over the ground field and a zero-cycle of degree a local unit. The cycle map then surjects onto classes fixed by the ground-field Galois group on every power, including when $a=m$.
\end{introcorollary}
\pproof{proofC}

The critical special orthogonal case $a=m$ has two components
in the reduced full-rank frame problem. Theorem~\ref{thm:critical-frame}
and Proposition~\ref{prop:critical-sharp} give the contraction result
there when $\ell>m$. Proposition~\ref{obstruction} explains the limitation at small odd primes.

\section{Proof strategy and dependencies}
\begin{center}
\Proofgraph
\begin{tikzpicture}
\node[box] (a) {Gram strata\\Lemma~\ref{gram}};
\node[ext,right=5mm of a] (b) {Good filtrations\\\cite{lor,mc}};
\node[ext,right=5mm of b] (c) {Classical invariants\\\cite{dcp,df}};
\node[box,below=8mm of a] (d) {Orbit extension\\Lemma~\ref{orbit}};
\node[box,below=8mm of b] (e) {Reduction and lift\\Lemma~\ref{lift}};
\node[box,below=8mm of c] (f) {Weight obstruction\\Section~\ref{proofA}};
\node[result,below=9mm of d] (g) {Sharp size\\Theorem~\ref{A}};
\node[result,below=9mm of e] (h) {Mixed products\\Theorem~\ref{B}};
\node[result,below=9mm of f] (i) {Cycles\\Corollary~\ref{C}};
\foreach \x/\y in {a/d,a/e,b/e,c/e,d/g,e/g,g/h,h/i} \draw[go](\x)--(\y);
\draw[go] (f.east) -- ++(3mm,0) -- ++(0,-27mm) -| (g.south);
\end{tikzpicture}
\end{center}
Dashed nodes are external. The Hodge identification additionally
uses \cite{zar}. For the critical extension the Gram calculation
leads to Lemma~\ref{lem:critical-order}, and good filtrations
together with \cite{coll} lead to Lemma~\ref{lem:critical-mult}.
The two lemmas and the ambient invariant theorem give
Theorem~\ref{thm:critical-frame}, followed by the weight argument
of Proposition~\ref{prop:critical-sharp}. The separate test in Proposition~\ref{obstruction} concerns the method for small primes.
\begin{center}
\Proofgraph
\begin{tikzpicture}
\node[box] (a) {Gram boundary\\Lemma~\ref{gram}};
\node[ext,right=5mm of a] (b) {Unipotent test\\\cite[Lemma~2.11]{coll}};
\node[ext,right=5mm of b] (c) {Ambient invariants\\\cite{dcp,df}};
\node[box,below=8mm of a] (d) {Boundary order\\Lemma~\ref{lem:critical-order}};
\node[box,below=8mm of b] (e) {Incidence map\\Lemma~\ref{lem:critical-mult}};
\node[box,below=8mm of c] (f) {Small primes\\Prop.~\ref{obstruction}};
\node[result,below=9mm of e] (g) {Critical generation\\Theorem~\ref{thm:critical-frame}};
\node[result,left=5mm of g] (h) {Optimality\\Prop.~\ref{prop:critical-sharp}};
\foreach \x/\y in {a/d,b/e,d/g,e/g,g/h} \draw[go](\x)--(\y);
\draw[go] (c.east) -- ++(3mm,0) |- (g.east);
\end{tikzpicture}
\end{center}
The incidence map uses the good filtration facts of Lemma~\ref{lift} and the hypothesis $\ell>m$. The small-prime statement instead tests its unipotent lifting step directly.

\section{Primitive frames and integral extension}
Choose a basis $x=(x_1,\ldots,x_d)$ of $L$ and let $A$ denote its
Gram matrix. Let $X$ be the affine $R$-scheme of $d$ columns $z$
in $V$ with $B(z_i,z_j)=A_{ij}$, imposing only $i<j$ in the
alternating case and $i\le j$ in the symmetric case. Set
$\eta=1$ for symmetric and $\eta=-1$ for alternating forms.
We may extend scalars faithfully flatly to a complete discrete
valuation ring with algebraically closed residue field and the
same uniformizer, by completed strict unramified extension.
Kernels computing fixed tensors commute with this extension
by flatness, using the coaction over the fraction field. Thus the
lattices and the submodules spanned by the proposed diagrams
can be compared there. No extension of the field of definition
of geometric cycles is implicit in this coefficient change.

\begin{lemma}\label{gram}
The Gram family is flat and normal and is a complete intersection.
Its special fiber is reduced. There the nonempty stratum of
kernel dimension $j$ has codimension
\[
                 j(m-a)+j(3j-\eta)/2 .
\]
The independent locus $X^\circ$ has complement of codimension
at least two in the total space.
\end{lemma}
\begin{proof}
On independent frames the differentials are onto. Indeed the
matrix $C=(B(z_i,\delta z_j))$ can be prescribed freely, and
$C+\eta C^t$ covers all required values, including alternating
matrices in characteristic two. Thus the dimension on this open
set in either fiber is $dN-d(d+\eta)/2$. It is nonempty by
primitivity. A kernel of dimension $j$ is contained in the
radical of the prescribed form. Its choice contributes $j(a-j)$
parameters. On each Grassmannian chart the remaining problem is
the independent one on the quotient of dimension $d-j$, of
dimension $(d-j)N-(d-j)(d-j+\eta)/2$. Subtraction gives the
formula. The generic Gram form is nonsingular, so all dependent
points lie over the closed point.

The special equations therefore have full height and form a regular
sequence locally along their zero set in the regular ambient fiber.
In the ambient scheme adjoining $\pi$ gives the same assertion with
one additional equation. Permuting this sequence in the local rings
shows that $\pi$ is regular on the quotient. This proves flatness,
and the generic Jacobian computation gives the complete intersection
everywhere. Both fibers are Cohen--Macaulay and smooth at generic
points, hence reduced. The generic fiber is geometrically integral
by Witt extension and transitivity of the connected symplectic or
special orthogonal group on nonsingular frames. In the orthogonal
case a sign can be changed by a reflection on the complement.
Flatness implies integrality of the total space. All points of
codimension one are smooth over $R$ by the formula, so Serre's
criterion proves normality.
\end{proof}

\begin{lemma}\label{orbit}
For the groups in Theorem~\ref{A} let $G$ be the corresponding
ambient group on $V$. Every $t\in I_n(J)$ gives a regular
$G$-equivariant map $X\to W=V^{\otimes n}$ taking $x$ to $t$.
\end{lemma}
\begin{proof}
The orbit map $G\to X^\circ$ has surjective differential at
the identity in both fibers. A tangent displacement of the
columns gives the specified part of a skew-adjoint endomorphism.
In detail, prescribe $B(Dx_i,v)=B(\delta x_i,v)$ on the frame
times the whole space. The tangent equations say this restriction
extends to an alternating form in the symmetric case and to a
symmetric form in the symplectic case. Extend on a complementary
block by zero and recover $D$ by perfectness. Translation handles
the other points. Both schemes are smooth over the base, so the
map is smooth. Witt's extension theorem gives transitivity on
geometric independent frames for the full isometry group. For
$\SO$ a nonisotropic vector in the reduced orthogonal complement
exists since its nondegenerate quotient has dimension $m-a>0$.
Reflection in it corrects the determinant while fixing the frame.
This proves surjectivity in all cases claimed.

The stabilizer over $R$ is smooth by base change of the orbit map.
Since it is flat, fixing $t$ on its generic fiber implies fixing
it everywhere. The regular rule $g\mapsto gt$ descends on the
smooth surjective covering to $X^\circ$. By Lemma~\ref{gram}
each coordinate extends across the complement by normality.
Equivariance follows by density, also after taking the product
with the smooth group.
\end{proof}

\begin{lemma}\label{lift}
In the setting of Theorem~\ref{A} every equivariant polynomial on
$X_k$ with values in $W_k$ is the restriction of an equivariant
polynomial on the ambient matrix space over $k$. Its value on the
given frame is spanned by reductions of the usual integral invariant
diagrams with fixed columns.
\end{lemma}
\begin{proof}
Work over the algebraic closure. For the connected ambient group,
the coordinate ring of copies of $V_k$ tensored with $W_k$ has a
good filtration, that is, a filtration by induced highest weight
modules. We recall why the standard good filtration facts apply.
For a symplectic space homogeneous polynomials on one copy are
sections of $\mathcal O(j)$ on the projective space of lines,
the corresponding induced modules. For an orthogonal space of
dimension at least three, restriction to the quadric of isotropic
lines has kernel the quadratic form times degree $j-2$ and is
onto, since $H^1(\mathbb P^{N-1},\mathcal O(j-2))=0$. The quotient
is the space of sections of the corresponding dominant line
bundle on the homogeneous quadric, hence induced. In dimension
three one uses the conic embedding, and in dimension four the
bundle on the two rulings has equal bidegrees. This proves the
one-copy assertion by induction. In dimension two the connected
orthogonal group is a torus. The tensor product theorem of
Wang, Donkin and Mathieu \cite[Theorem 2.2]{lor},
\cite[2.2.3]{mc} handles arbitrary copies and the tensor factors
$W_k$. The good filtration vanishing criterion
\cite[II.4]{jan} gives vanishing of higher rational cohomology
by taking the trivial Weyl module in the first argument.
Direct sums over polynomial degrees are allowed, for example
by the rational cochain complex with tensor powers of the
coordinate algebra of the group.

Use the Koszul complex for the prescribed equations, including their constant terms. This avoids any assumption on the height of the homogeneous zero Gram locus before removing the unimodular part of the frame. The Koszul complex is exact in positive degrees by localization. Indeed, at a point
of the fiber the equations form a regular sequence by
Lemma~\ref{gram}, and elsewhere one is a unit. Every term is a
finite sum of copies of the acyclic ambient module because the
equations are invariant. Breaking the resolution into short exact
sequences from its left end proves acyclicity of each successive
image and surjectivity on invariants at the final step. For the
full orthogonal group average the lifted map over the two
components, using that two is invertible.

Evaluate against $n$ new vector variables via the perfect form.
The first fundamental theorem for the symplectic and orthogonal
groups \cite{dcp}, in the forms recalled in \cite[pp.~4 and~12]{df}, gives a polynomial in pairings and, for
$\SO$, determinants. Take the component multilinear in the new
variables. A product of two determinants is the determinant
of cross pairings times a unit determined by the basis and the
form. Explicitly, for square column matrices $Y,Z$,
\[
               \det(Y^tBZ)=\det(B)\det Y\det Z .
\]
Thus at most one determinant is needed. Its columns taken from
the fixed frame contract an ambient volume by those vectors.
Each other free slot is paired or occupied by a fixed vector.
The diagram formulas themselves lift over $R$. This argument
does not polarize repeated columns by dividing by factorials.
\end{proof}

\section{Exact input size}\label{proofA}
\begin{proof}[Proof of Theorem~\ref{A}]
Choose lifts of a basis of a nondegenerate complement to the
radical in $L_k$. Their span $L_0$ is unimodular, and orthogonal
projection gives
\[
            V=L_0\perp V',\qquad L=L_0\perp L',\quad
            \operatorname{rank} L'=a .
\]
The remaining fixed submodule is primitive. Expanding tensors
slotwise reduces to $V'$ and trivial letters from $L_0$.
The inverse form of $V'$ is the inverse form of $V$ less the
inverse form on $L_0$, the latter a tensor of fixed vectors.

Apply Lemmas~\ref{orbit} and \ref{lift} on the reduced space.
Every invariant has the same reduction as a sum of the stated
integral diagrams. The intersection defining $I_n$ is saturated,
so the difference belongs to $\pi I_n$. Nakayama's lemma in
each finite degree proves spanning. A determinant with $j$ fixed
columns gives a block of size $M-j$. For the full orthogonal or
symplectic group only the linear and pair tensors occur.

For sharpness in the special orthogonal case, over the algebraic
closure of $k$ choose a hyperbolic decomposition
\[
             V'_k=L'_k\oplus Z\oplus (L'_k)^* .
\]
The middle summand is nondegenerate of dimension $m-a$.
Give the summands weights $1,0,-1$ by a one-parameter subgroup,
and weight zero to the removed $L_0$. Each contraction preserves
weights. Fixed vectors in $L'_k$ have weight one. The reduced
metric and the volume have weight zero, so a partial volume
contracted by $j$ such vectors has weight $j$ or vanishes.
Thus all reduced input tensors have only nonnegative weights.
The weight-zero part of every input of size less than $M$ is
fixed by the entire orthogonal group on $V'_k$ acting trivially
on $L_0$: the diagram expansion leaves only metrics and $L_0$
vectors there. Products and contractions can give weight zero
only from these weight-zero parts. A reflection negates the
nonzero reduced volume, which in odd characteristic rules out
any shorter bound. This proves Theorem~\ref{A}.
\end{proof}

\section{Correlated orientations}\label{proofB}
\begin{proof}[Proof of Theorem~\ref{B}]
Connected-product invariants are tensor products of the individual
invariants. To see integrality, each saturated invariant lattice
is a direct summand as an $R$-module. Expand by such complements
and intersect with the rational product of invariant spaces.
The determinant quotient acts on the diagrams of Theorem~\ref{A}
by the sign of the set of volume-bearing factors. Use one volume
at most per system by the determinant identity, taking the
contractions afterwards. Averaging over $H$, whose order is a
unit, retains exactly supports in $C$. This argument only uses
the signs on the diagrams. In the noncritical case one can also
lift a reflection integrally using a vector of unit norm in $T$.

Each support in $C$ is a disjoint union of minimal nonempty
supports: subtract a smaller support by binary addition and
iterate. This proves the product upper bound. For the lower
bound fix $c\in\mathcal M(C)$ and consider $\Omega_c$ with
just its prescribed positions. Use the independent weight
gradings of the preceding proof. In simultaneous weight zero,
a contributing product has no contracted volume. In each
system with $M_i$ output slots it has space for at most one
full volume. Project onto the simultaneous reflection signs
of $\Omega_c$ by averaging at odd characteristic. Every required
volume must occur, so the input supports partition $c$ and each
is a codeword. Minimality forces one input with at least $\operatorname{wt}(c)$
slots. A metric on a moving part cannot be supplied by products
of fixed vectors, giving also the bound two.

Each surviving diagram can be made from a single $\Omega_c$,
the metric tensors and fixed vectors, allowing contractions.
Hence a scalar realizing every $\Omega_c$ need be used only
once on each term. Conversely these volumes are among the
invariants. This gives both inclusions of ideals. For scalar one,
disjoint products of minimal supports suffice. This proves
Theorem~\ref{B}.
\end{proof}

\begin{prop}[A smaller contraction test]\label{code}
Let $c_1,\ldots,c_j$ generate $C$ over $\F_2$. Suppose for each
repeated system $i$ in these supports that $M_i!$ is a unit.
Then testing just the classes $\Omega_{c_\nu}$ suffices for
surjectivity. If every $M_i!$ is a unit the exact contraction
bound is
\[
       \max\big(2,\min\{b:\langle c\in C:\operatorname{wt}(c)\le b\rangle=C\}\big).
\]
\end{prop}
\begin{proof}
A complete pairing of two identical volumes equals $M_i!$
times a unit by the determinant expansion, so repeated systems
can be removed. This realizes binary addition. Conversely each
input of length at most $b$ in simultaneous weight zero is a
sum of terms of supports of weight at most $b$. Contractions
are equivariant for the independent orthogonal groups on the
reduced spaces and cannot create reflection signs outside their
binary span. The necessity follows by applying the sign projection
to each target volume.
\end{proof}

For example take three systems of equal moving data with
$H$ generated by $(-1,-1,-1)$. The three double supports are
minimal. Two suffice under the unit condition. For a single
system the formula for ideals is stronger than iterating a
per-slot denominator: repeated occurrences of the volume
are eliminated before invoking a cycle.

\section{Cycle classes}\label{proofC}
\begin{proof}[Proof of Corollary~\ref{C}]
For a K3 surface the free Betti lattice in degree two is
unimodular by Poincar\'e duality. The divisor lattice is
primitive by the integral $(1,1)$ theorem and is nonsingular
over $\Q$ by the index theorem. The Hodge group on $T_\Q$
is special orthogonal by \cite[Theorem~2.2.1]{zar}, as recalled in \cite[\S2.2]{var}, under the stated
endomorphism hypothesis. The integral Hodge lattice commutes
with completion since it is the intersection with a rational
subspace. The classes in degrees zero and four are supplied by
the surface and a point. The middle inverse form is the
diagonal less the two outer products. Repeated tensors of these
classes are cycles. Contraction in two middle slots is diagonal
pullback followed by integration in that factor, with the result
still integral. The torsion-free K\"unneth decomposition and
Theorem~\ref{B} now give the ideal formula, including zero if
no multiple is realized. Necessity uses the actual middle
class in its specified degree, without quotienting by decomposables.

For Tate classes use geometric \'etale cohomology, $\ell$ invertible
in the field, with $V=H^2(1)$ and $L$ the geometric divisor
lattice completed at $\ell$. Assume explicitly that divisor classes
over the field span $L$, that a zero-cycle over it has degree a
unit in $R=\Z_\ell$, and that the Zariski closure on $T_K$
is the entire orthogonal group. Here $K$ denotes the coefficient
fraction field. The Kummer sequence gives primitivity: the quotient
by completed divisors embeds in the torsion-free Tate module of
the Brauer group. The normalized zero-cycle replaces the point
above. Theorem~\ref{A} now uses only the metric and fixed vectors.
The same proof applies to the mixed statement whenever the joint
group is as in Theorem~\ref{B}. This proves Corollary~\ref{C}.
\end{proof}

\subsection{Boundary checks}
For a complex projective K3 surface of Picard number $\rho\le10$
one has $a\le\rho<22-\rho=m$ at every odd prime. With endomorphism
field $\Q$ every such prime therefore admits the single test.
In Picard rank one with primitive polarization of square $2d_0$,
the exact size is $21$ away from $2d_0$ and $22$ at every odd
divisor of $d_0$. The increase by one concerns invariant generation
even when cycles of smaller degree are freely available. In rank
seven with unimodular fixed lattice the test is at seven positions,
but the theorem produces no horizontal volume cycle.

For a symplectic example take curves with integral degree-one
zero-cycles and full product symplectic Hodge group on their
first cohomologies. Odd slots use the alternating pairing.
K\"unneth, the diagonal and Theorem~\ref{A} with $L=0$ give
integral Hodge on arbitrary products with repetitions, even at two.
The signs of permutations are units. The same argument works
whenever the only nontrivial moving cohomology is a symplectic
middle degree with a realizable metric and the remaining slots
have integral algebraic bases with perfect duals.

\section{A divided exterior tensor in the critical case}
\label{sec:critical-frame}

Suppose now that $a=m$. After removing the unimodular part of
the fixed lattice, we have $N=2m$, $\operatorname{rank} L=m$,
and the Gram matrix $A$ of a basis $x=(x_1,\ldots,x_m)$ of $L$
vanishes modulo $\pi$. We work over a complete discrete valuation
ring $R$ with algebraically closed residue field $k$ of odd
characteristic $\ell$. The generic Gram matrix is nonsingular.
Write $B$ for the symmetric form, $G=\mathrm{SO}(V)$,
$W=V^{\otimes n}$ and
\[
 c=\min_{i,j} v_\pi(A_{ij})\ge1,\qquad
 E(z)=z_1\wedge\cdots\wedge z_m .
\]
We embed exterior powers in tensor powers by the alternating sum
on a decomposable wedge. A contraction below uses the perfect
form $B$.

There is a choice of the middle Hodge star $*$ with $*^2=1$
and $*E(x)\equiv E(x)\pmod{\pi}$. To see the normalization, take
isotropic dual vectors $f_i$ with $B(x_i,f_j)=\delta_{ij}$ and
$B(f_i,f_j)=0$. They exist over $k$ by a hyperbolic basis and
lift by smoothness. Indeed while keeping the linear constraints
fixed, varying the dual vectors by the reduced $x_i$ changes
their Gram matrix by an arbitrary matrix of the form $C+C^t$.
Put $u=x-fA/2$ in column notation. The frame $(u,f)$ is
hyperbolic. For $\alpha,\beta\in\bigwedge^m V$ define the star by
\[
 \alpha\wedge *\beta=(-1)^m\langle\alpha,\beta\rangle_B
                   \,E(u)\wedge E(f),
\]
where the induced form on decomposable wedges is the determinant of the matrix of pairings. Testing against the basis wedges gives $*E(u)=E(u)$. The square is $(-1)^{m^2}$ times the determinant of the hyperbolic Gram matrix, hence one. Indeed the two complementary wedge permutations give the sign $(-1)^{m^2}$ and the two complementary minors of the pairing give its determinant by Laplace expansion. It satisfies
\[
                  *E(x)=E(u-fA/2).
\]
Indeed the star spans the exterior line of the orthogonal
complement over the fraction field, and wedging with $E(f)$
fixes the coefficient. More explicitly, the columns of $u-fA/2$ pair to zero with $x=u+fA/2$, and $B(f_i,x_j)=\delta_{ij}$. The defining identity with $\alpha=E(f)$ therefore gives coefficient one. Consequently the tensor
\[
              \Delta=\frac{E(x)-*E(x)}{2\pi^c}
                  \ \in\ \bigwedge^m V
\]
is integral and primitive. The terms involving one $f_i$ record
the entries of $A/(2\pi^c)$ up to sign in distinct basis
coordinates. The star commutes with $G$, so $\Delta$ is fixed
by the pointwise special orthogonal stabilizer of $x$.

\begin{theorem}[Critical case with contractions]
\label{thm:critical-frame}
If $\ell>m$, all integral tensors fixed by the generic
pointwise stabilizer of $x$ in $G$ are generated by $x_i$,
the metric tensor, a primitive volume of $V$, and $\Delta$,
using tensor products, permutations, linear combinations and
contractions. In particular the bound on the number of input
positions is $2m$, with no bound required on $n$ or $c$.
\end{theorem}

The case $m=1$ is immediate since $x_1$ and $\Delta$ form a
basis. We assume $m\ge2$. We supply two details of the proof,
one concerning orders at the boundary and one concerning
covariants in positive characteristic.

Let $X$ be the affine scheme of $m$ columns in $V$ with Gram
matrix $A$. Its special fiber consists of two components $C_+$
and $C_-$, labelled by $*E(z)=\pm E(z)$ on their independent
frames. Indeed maximal totally isotropic planes form two
special orthogonal orbits interchanged by an isometry of
determinant $-1$. On each orbit the star has the indicated sign
on the exterior line. An isotropic $(m-1)$-plane is contained
in one maximal plane of each type, as seen in its orthogonal
quotient of dimension two. Thus both closures contain the
rank $m-1$ locus. Lower ranks belong to its closure.
The rank $m-j$ stratum has codimension $j(3j-1)/2$ in the
special fiber by choosing the kernel and then independent
isotropic columns. The Gram equations have the expected
codimension on both fibers, so the complete intersection is
flat. The independent frames are smooth over $R$ by the Gram
differential, and the dependent locus has codimension at least
two in the total space. In particular the special fiber is
generically smooth and Cohen--Macaulay, hence reduced. The
total space is normal by Serre's criterion and integral by
flatness and geometric integrality of the generic orbit.

\begin{lemma}[Order at the opposite component]
\label{lem:critical-order}
Suppose $F$ is regular on $X$ and has order at least $b>0$
along $C_+$. On the incidence space of pairs $(S,z)$ where
$S$ is a maximal isotropic plane of type $-$ and $z$ is an
$m$-tuple in $S$, the restriction of $F$ is divisible by the
$s$-th power of the determinant of the tuple, where
$s=\lceil b/c\rceil$. This assertion is in local
trivializations of the determinant line of $S$.
\end{lemma}

\begin{proof}
It suffices to check the generic point of the determinant
divisor. The incidence space is the total space of a vector
bundle on a smooth irreducible variety, and the divisor is
irreducible and reduced by its matrix description in a
trivialization. There the first $m-1$ columns $z'$ are
independent. Write the Gram matrix in blocks
\[
 A=\begin{pmatrix}P&q\\q^t&d_0\end{pmatrix}.
\]
Over the smooth base of the first columns with Gram $P$ choose,
\'etale locally, isotropic duals $y$ by the same smoothness
argument as above. Choose a hyperbolic basis $h,h'$ of the
orthogonal plane, with $B(h,h')=1$. The last column has the
unique expression
\[
 z_m=z'\alpha+y(q-P\alpha)+uh+vh',\qquad
 uv=(d_0-2\alpha^t q+\alpha^t P\alpha)/2=\pi^c w.
\]
At the generic rank $m-1$ boundary the coefficients $\alpha$
are independent variables. The constant, linear and quadratic coefficients of the numerator in the equation for $uv$ involve respectively $d_0,q,P$. The off-diagonal entries of $P$ occur with coefficient two. Thus $w$ is a unit there, since
at least one entry of $\pi^{-c} A$ is a unit and $2$ is
invertible. After interchanging $h,h'$ if needed, $C_+$ is
given by $\pi=u=0$ and $C_-$ by $\pi=v=0$.

Localize the base including $\alpha$ at the generic point of
its special fiber, giving a discrete valuation ring. Using the
equation for $uv$, write $F$ as a sum of terms $a_i u^i$
for $i\ge0$ and $b_j v^j$ for $j>0$, after clearing any
denominator that is a unit at the boundary. At $C_+$ the
substitution $u=\pi^c w/v$ gives distinct Laurent powers of
$v$, which is transcendental in the residue field over that
of the base. Hence $v_\pi(a_i)+ci\ge b$ for every $i$.
On $C_-$ the restriction is therefore divisible by $u^s$.
Any cleared denominator stays a unit at the generic point of the rank $m-1$ divisor. The incidence projection has the same local determinant coordinate there. Indeed, once the first $m-1$ columns are fixed, the isotropic quotient has dimension two and the chosen component determines a unique last isotropic line. On this chart the plane of type $-$ in the incidence space
is spanned by $z'$ and $h$, and $u$ gives its determinant
coordinate up to a unit. This proves the assertion.
\end{proof}

\begin{lemma}[Equivariant multiplication on the incidence space]
\label{lem:critical-mult}
Let $\mathcal S$ denote the tautological bundle on the component
of type $-$ of the maximal isotropic Grassmannian over $k$.
For $s,r\ge0$ the restriction map
\[
 \begin{split}
 k[V_k^m]_r\otimes (V_k^*)^{\otimes ms}
 &\longrightarrow
 H^0\left((\det\mathcal S^*)^s\otimes
 \operatorname{Sym}^r(\mathcal S^*\otimes k^m)\right)
 \end{split}
\]
is surjective with good kernel if $\ell>m$. Here subscript $r$
denotes homogeneous degree, and each group of $m$ covectors is
restricted to the plane and wedged. Surjectivity persists after
tensoring with $W_k$ and taking $G_k$-invariants.
\end{lemma}

\begin{proof}
The source has a good filtration by the good filtration of the
polynomial ring on copies of the natural module and the tensor
product theorem. This follows degree by degree as in Lemma~\ref{lift}, using \cite[Theorem~2.2]{lor}. The source and target are finite-dimensional rational $G_k$-modules, the latter by properness of the Grassmannian, and restriction and exterior multiplication commute with $G_k$. By \cite[Lemma~2.11]{coll}, surjectivity on invariants of a maximal unipotent subgroup $U$ suffices to give both surjectivity and a kernel with a good filtration. This criterion does not require that the target be known in advance to have a good filtration.

Choose a plane $S$ of type $-$ and a complementary isotropic
plane $S'$. Take $U$ to be the unipotent radical of the
stabilizer of $S'$ extended by a maximal unipotent subgroup
$U_0$ of its Levi group $\mathrm{GL}(S)$. For clarity, $U$ is maximal unipotent because the inverse image of a Borel subgroup of the Levi in the parabolic is a Borel subgroup of $G_k$. Its unipotent radical is the group just described. The orbit $U S$ is
dense in the chosen Grassmannian component. Indeed planes
transverse to $S'$ are graphs of skew maps from $S$ to $S'$,
and the radical acts by translations on these graphs.
Evaluation at $S$ is thus injective on $U$-fixed sections.
Their values are $U_0$-invariant polynomials on $S^m$ times
the $s$-th power of a volume covector of $S$.
Each such polynomial lifts by the projection $V_k\to V_k/S'=S$,
since $U$ acts on the quotient through $U_0$.
Since $U_0$ acts trivially on the determinant line, the fixed section evaluated at $S$ separates as a fixed polynomial times a chosen generator of the determinant power. The volume covector lifts by the same projection and the
alternating embedding divided by $m!$ on each group of covectors.
This gives a $U$-fixed preimage with the required evaluation,
proving the first assertion. Indeed, the composite of the alternating embedding with the exterior quotient is $m!$ times the identity, and equality of the sections at $S$ gives equality on the dense orbit by equivariance. The kernel tensored with $W_k$
still has a good filtration and has vanishing first rational
cohomology, proving the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:critical-frame}]
Let $t\in W$ be invariant under the generic stabilizer. On the
generic orbit the rule $g x\mapsto gt$ defines a regular
equivariant map $f$ by faithfully flat descent. The map
$G\to X$, $g\mapsto gx$, is smooth on its image by the
extension of alternating forms on the span of the frame.
Its image contains every independent special frame of type
$+$ by Witt extension and the determinant sign. Since the
pullback of $f$ is regular there, $f$ has no pole at $C_+$.
For example, a pole of positive order at the generic point
would retain that order on a smooth covering, where $\pi$
is again a uniformizer.

Let $b$ be the least nonnegative integer making $F=\pi^b f$
regular on $X$. It exists because $X$ is affine. If $b>0$,
apply Lemma~\ref{lem:critical-order} coordinatewise. After
division by the $s$-th power of the tuple determinant on the
incidence space, the resulting equivariant polynomial along
the fibers is a section with coefficients in
$W_k\otimes(\det\mathcal S^*)^s$. The dual power occurs because
the determinant itself takes values in $\det\mathcal S$.
Applying Lemma~\ref{lem:critical-mult} in each homogeneous
degree expresses the restriction of $F$ to $C_-$ as
\[
                        P(z)\big[E(z)^{\otimes s}\big],
\]
where $P$ is an equivariant polynomial with values in
$\operatorname{Hom}(V_k^{\otimes ms},W_k)$. The square brackets
use the alternating tensor embedding, so evaluation of an
ordered group of covectors gives exactly the corresponding
determinant.

By the first fundamental theorem on the ambient vector space,
$P$ lifts to an equivariant polynomial $\widetilde P$ over $R$
built from the metric, the volume and vector variables. Indeed
one tests the tensor slots against independent vectors and takes
the component of degree one in each test vector. Put
\[
          J(z)=\frac{E(z)-*E(z)}2,\qquad
          H(z)=\widetilde P(z)\big[J(z)^{\otimes s}\big].
\]
Modulo $\pi$, $J$ equals $E$ on $C_-$ and zero on $C_+$.
Thus $F-H$ vanishes on both components of the special fiber,
which is reduced. It follows that $(F-H)/\pi$ is regular.
At the prescribed frame
\[
 \pi^{-b}H(x)=
 \pi^{cs-b}\widetilde P(x)\big[\Delta^{\otimes s}\big]
\]
is an integral expression in the asserted generators.
Set $t'=t-\pi^{-b}H(x)$. The equivariance of $H$ implies that $t'$ is still fixed. Its generic orbit map is $f'=f-\pi^{-b}H$, and $\pi^{b-1}f'=(F-H)/\pi$ is regular. This strictly lowers the exponent in the induction. It suffices to prove spanning modulo $\pi$ for the exponent-zero case.

Finally for $b=0$ the equivariant map reduces on the entire
special Gram fiber. The invariant Gram quadrics form a regular
sequence there in the ambient polynomial ring, in the sense
that they cut out the fiber as a complete intersection.
Successive quotients of the polynomial ring tensored with
$W_k$ have vanishing positive rational cohomology, starting
with good filtration and using the exact sequences for
multiplication by each quadric. Hence the reduced equivariant
map lifts to the ambient polynomial ring over $k$. The same
first fundamental theorem expresses its value at $x$ modulo
$\pi$ by the indicated diagrams. Together with the induction,
this gives the asserted spanning modulo $\pi$ in every degree.
The generic fixed lattice is saturated in $W$, so reduction
has kernel exactly $\pi$ times that lattice. Nakayama's lemma
finishes the proof.
\end{proof}

If the fixed vectors and the metric are available as cycle
classes and all the displayed tensor operations are realized
by correspondences, surjectivity on all powers in this model
is therefore equivalent to algebraicity of the volume and
$\Delta$. This is a criterion with two classes. The divisibility
defining $\Delta$ in cohomology does not by itself give
divisibility of a cycle.

The factorial in Lemma~\ref{lem:critical-mult} is confined to groups of $m$ slots. The order estimate of Lemma~\ref{lem:critical-order} holds at every odd prime. The next calculation, given after the sharpness proof, isolates the failure of the unipotent test at the remaining primes.

\begin{prop}[Sharp input size in the critical case]
\label{prop:critical-sharp}
Under Theorem~\ref{thm:critical-frame}, allow contractions and
measure the number of positions in the largest fixed input.
The least bound is $2m$, except for $m=1$ when it is one,
and for $m=2$ with $\pi^{-c} A$ invertible when it is two.
\end{prop}

\begin{proof}
For $m\ge3$, give the reductions of the hyperbolic vectors
$u_i,f_i$ weights $1,-1$ respectively. The reduced metric and
volume have weight zero. The fixed vectors have weight one
and $\Delta$ has weight $m-2$, by the one-$f_i$ terms in
its expansion. Every reduced fixed input has only nonnegative
weights by Theorem~\ref{thm:critical-frame}. Its component of
weight zero therefore uses only metric and volume.
Pairs of volumes eliminate by the determinant identity. On
fewer than $2m$ output positions any remaining single volume
must have two legs connected by metric contractions, giving
zero by antisymmetry. Consequently the weight-zero part of
any expression in shorter fixed inputs is invariant under
the full orthogonal group, whereas the primitive volume
changes sign under a reflection.

For $m=2$ and $\pi^{-c} A$ singular modulo $\pi$, choose
the basis so that its reduction is diagonal with only the
first entry nonzero. Then $\Delta$ reduces to a nonzero
multiple of $f_1\wedge u_2$. Give $u_1,u_2$ weights $1,2$
and their respective duals the opposite weights. The fixed
vectors and $\Delta$ again have strictly positive weights and
the same argument applies.

If $m=2$ and $\pi^{-c} A$ is invertible, diagonalize its
reduction with two nonzero entries. Then $\Delta$ reduces
to a combination of $f_1\wedge u_2$ and $u_1\wedge f_2$
with both coefficients nonzero. Hence $\Delta\wedge\Delta$
is a primitive volume, since $2$ is a unit. Its alternating
tensor is obtained by a signed sum over $(2,2)$-shuffles
of two copies of the alternating tensor of $\Delta$.
Size two suffices, and size one cannot suffice since fixed
vectors lie in $L$ and cannot generate the perfect metric.
The case $m=1$ was settled by the basis above.
\end{proof}

\begin{prop}[Obstruction to unipotent lifting]\label{obstruction}
Let $\ell$ be odd with $\ell\le m$. For every $s\ge1$ and $r=0$ in the map of Lemma~\ref{lem:critical-mult}, the induced map
\[
 \big((V_k^*)^{\otimes ms}\big)^U
 \longrightarrow H^0\big((\det\mathcal S^*)^s\big)^U
\]
has zero image and one-dimensional target.
\end{prop}
\begin{proof}
Keep the planes $S,S'$ and the group $U$ used in the proof of Lemma~\ref{lem:critical-mult}. The quotient projection $V_k\to V_k/S'\simeq S$ pulls back a nonzero volume covector of $S$ to a $U$-fixed exterior covector on $V_k$. Its restrictions to the planes, raised to the $s$-th tensor power, give a section nonzero at $S$. Evaluation at $S$ is injective on fixed sections by density of $US$, and its target is a line.

Now restrict any $U$-fixed tensor to $S$. The result is $U_0$-invariant. The diagonal torus in a basis adapted to $U_0$ normalizes $U_0$, so each torus weight component of this tensor is $U_0$-fixed. Only the weight $\det^{-s}$ can have nonzero image in $(\det S^*)^s$. Write $v$ for this weight component. Then $v$ transforms by $\det^{-s}$ under the entire Levi group $\mathrm{GL}(S)$. Indeed, after twisting by $\det^s$ the vector is fixed by the torus and $U_0$, hence by their Borel subgroup. Its orbit map descends to a regular map from the complete connected flag variety to an affine space. Every coordinate is constant, proving the assertion without semisimplicity.

In a dual basis, only words containing all $m$ labels once in each successive block of length $m$ contribute to the exterior image. The symmetric group on the labels acts freely on these words by simultaneous relabelling. A permutation $\tau$ multiplies the coefficient of a word by $\operatorname{sgn}(\tau)^s$, since the permutation matrix acts on $v$ by that scalar. The same sign occurs on wedging each block and comparing with its chosen volume covector. The total contribution of each orbit is consequently $m!$ times the contribution of one word. This is zero in $k$. The section vanishes at $S$, as required.
\end{proof}

This calculation rules out the indicated maximal-unipotent lifting argument for every positive determinant power in fiber degree zero. It does not decide surjectivity after tensoring with $W_k$ and taking $G_k$-invariants, or the critical generation statement itself, in these characteristics. For example, take $W_k=V_k^{\otimes ms}$. The identity endomorphism of $W_k$ is invariant. Its restriction and exterior projection on the dual slots give the nonzero section sending a tensor of $s$ determinant lines into $W_k$ by the alternating embeddings. To see this, evaluate each group of $m$ dual slots on a wedge of basis vectors of the isotropic plane. The resulting determinant expansion has distinct ordered basis words with coefficients $\pm1$. No factorial is required for this particular lift.

\section{Limits and interpretation}
The critical extra generator can already be necessary in low rank.
Take $m=2$ with hyperbolic basis $u_i,f_i$ and
$x_i=u_i+\pi f_i$. Then $A=2\pi I$ and $\Delta$ reduces, up to
sign, to $f_1\wedge u_2+u_1\wedge f_2$. This has weight zero for
equal positive weights on the $u_i$, but is not orthogonally
invariant, as seen by swapping the two hyperbolic planes.
The metric, the fixed vectors and the ambient volume alone could
only give an orthogonally invariant part of weight zero on two
positions. Thus a formal division in the exterior lattice cannot
be dropped from the criterion.

For a coefficient extension in the critical case the two tests
are imposed after tensoring the original cycle image with that
extension. Faithful flatness detects equality of submodules.
For $\ell\le m$ the lifting of the alternating covectors in
Lemma~\ref{lem:critical-mult} is not justified by the factorial
argument. For symmetric forms at two there are more fundamental
issues. Domokos and Frenkel \cite{dyad} construct indecomposables
in arbitrarily high multilinear degrees in characteristic two.
This paper does not infer any cycle defect from those examples.
Nor does it assert that a bound on generators for invariant
tensors implies their algebraicity.

\section{Code and reproducibility}
The program \texttt{frames.cu} counts ordered pairs by rank and Gram entries for $q(x)=\sum_j x_{2j-1}x_{2j}$ and its polar form. The nine cases in \texttt{histogram.csv}, including a dyadic comparison, cover $1,325,018,952$ pairs. The independent \texttt{verify\_frames.py} convolves counts on hyperbolic planes. For dependent pairs it separates $x=0$ from $x\ne0$, $y=tx$. Fixing odd coordinates gives one linear equation unless all are zero, when $q=0$. Totals, ranks over zero and checksums agree. No proof uses these counts.

The paper and its reproducibility supplement are archived together
at Zenodo \cite{archive}, DOI \href{https://doi.org/10.5281/zenodo.25908673}{10.5281/zenodo.25908673}. The supplement
includes the programs, reference outputs and instructions for
running the checks in a clean working directory.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, writing and computational checks. The archived GPU enumerations are accompanied by CPU checks. The arguments are presented for independent review. No formal verification is claimed.

\end{document}